\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={CPT and spin--statistics from the turns of a square: two theorems at finite lattice spacing, and exact CPT at an ultraviolet wall},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{CPT and spin--statistics from the turns of a square: two theorems
at finite lattice spacing, and exact CPT at an ultraviolet wall}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
CPT symmetry and the link between spin and statistics are proved in
relativistic field theory from Lorentz boosts, continued to complex
values. A physical short-distance cutoff breaks the boosts. What happens
to the two theorems there?

In flat Euclidean four-space, with time obtained by reflection-positive
reconstruction, neither needs a boost. Each needs one turn in a plane
that contains the direction to be continued to time. If the measure is
invariant under a half turn, the half turn followed by the reflection is
an antiunitary symmetry of the reconstructed theory. It commutes with
the transfer matrix, keeps momentum and reverses charge. That is CPT. If
the measure is invariant under a quarter turn, a field that changes sign
under the full turn must be a fermion, and one that does not must be a
boson. The proofs take a few lines and hold at finite lattice spacing,
with interactions, for every spin.

We apply them to a programme in which space is a closed three-sphere
advancing through flat four-space, with a physical cutoff. On its
lattice, the Hurwitz quaternions, both turns are exact. So CPT holds at
the cutoff itself although boosts do not, every CPT-odd term is absent
at every dimension, and every correlator of a particle equals its
antiparticle's by the lattice's symmetry alone, so their masses are
equal wherever the reconstruction gives states. With the leaf in the sum
every fermion quantum up to \(\tfrac38\) of the cutoff has positive
weight in every gauge field. A known way for chiral gauge theories to
lose CPT needs a loop in space that cannot be shrunk, and a three-sphere
has none.

A particle and an antiparticle that differ in mass, at any precision,
would refute the programme.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25716947}{10.5281/zenodo.25716947},
with its verification scripts (tests 148, 656, 657, 700, 3022 and 3076,
and \texttt{p9\_checks.py}) and run log. Appendix V indexes every
displayed result against the check that verifies it and discloses the
use of AI systems. The author's other work is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

Two facts about matter are usually derived from relativity. Every
particle has an antiparticle of exactly the same mass, which is a
consequence of CPT symmetry. And particles of half-integer spin obey the
exclusion principle, while those of integer spin do not. The standard
proofs continue Lorentz boosts to complex values, because only there is
the total reversal of space and time connected to the identity.

That raises a question for any theory with a physical shortest length. A
cutoff breaks boosts. Greenberg (2002) showed that losing CPT means
losing Lorentz invariance, but the converse is false, and an effective
theory without Lorentz invariance has many CPT-odd terms, some of them
excluded to extraordinary precision. So something has to say why CPT
survives.

This paper gives the answer for theories that are built in flat
Euclidean four-space and get their time from Osterwalder--Schrader
reconstruction. The answer is a small piece of plane geometry: the
symmetries of a square.

\textbf{What is known.} The two theorems are due to Pauli (1940, 1955),
Lüders (1954), Jost (1957) and Burgoyne (1958). Osterwalder and Schrader
(1973) moved the setting to Euclidean space, where the total reversal is
an ordinary rotation. Witten (2025) uses it that way. Goodhew,
Thavanesan and Wall (2026) separate the ingredients in the continuum: a
half turn and a consequence of positivity together give the CPT-type
symmetry, and they remark that the spin--statistics theorem needs
quarter turns as well. Freed and Hopkins (2021) prove both for
invertible topological theories. On a spatial lattice with continuous
time the CPT-type symmetry is not automatic, and Seiberg, Shao and Zhang
(2025) study models where it is imposed. In this programme, {[}W4{]}
gives the rotation, its lift to spinors, and the statement that CPT is
exact at the cutoff, by Jost's argument.

\textbf{What is new.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{CPT at finite spacing (Theorem 1).} An exact antiunitary
  operator, from a half turn and the reflection alone. Jost's analytic
  continuation is not used, so no continuum limit is needed.
\item
  \emph{Equal decay rates without positivity (Corollary 2).} Every
  correlator of a particle equals its antiparticle's, with the half
  turn's lift on the spinor. The part of CPT that experiments test needs
  only the half turn.
\item
  \emph{Spin and statistics at finite spacing (Theorem 2),} from a
  quarter turn, for every spin and with interactions, and an example
  showing that half turns are not enough.
\item
  \emph{The cutoff of this programme (Section 5):} which turns it keeps
  and what follows.
\item
  \emph{The closed universe (Section 6):} where CPT acts on a closed
  leaf, and why expansion does not break it.
\end{enumerate}

We have not found Theorems 1 and 2 stated at finite spacing elsewhere.
The separate ingredients are standard.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-setting}{%
\subsection{2. The setting}\label{the-setting}}

Units are \(c = \hbar = 1\).

\begin{itemize}
\tightlist
\item
  \textbf{The leaf and its advance.} Space is one three-dimensional
  hypersurface, the leaf, moving along its normal through flat Euclidean
  four-space \(E^4\). The normal is the \emph{advance}, coordinate
  \(x_4\). There is no time in \(E^4\). Lorentzian physics is obtained
  by Osterwalder--Schrader reconstruction along the advance {[}W4{]}.
  Everything in Sections 3 and 4 holds for any Euclidean theory with a
  chosen direction to reconstruct along.
\item
  \textbf{The measure.} \(\langle X\rangle\) is the expectation of a
  polynomial \(X\) in the Euclidean fields, which at different points
  commute or anticommute.
\item
  \textbf{The reflection.} \(\theta\) reverses \(x_4\). Its lift
  \(\Theta\) to the fields is antilinear, reverses the order of
  products, and has \(\Theta^2 = 1\). It is the Euclidean form of taking
  the adjoint. The measure is \emph{reflection positive} if
  \[(F, G) = \langle\Theta(F)\,G\rangle, \qquad (F, F) \ge 0 \tag{1}\]
  for all \(F\) built from fields at \(x_4 > 0\). The reconstructed
  space of states is the set of such \(F\) with this inner product, and
  a step along the advance acts on it as the transfer matrix.
\item
  \textbf{The turns.} \(r\) is the quarter turn in the plane of \(x_4\)
  and one leaf direction \(x_1\). A field multiplet carries a lift of
  \(r\), and \(r^4\), the full turn, acts on it as \((-1)^{2s}\), with
  \(s\) its spin. For a Dirac field, with Hermitian \(\gamma_\mu\),
  \[r = \frac{1 + \gamma_1\gamma_4}{\sqrt2}, \qquad r^2 = \gamma_1\gamma_4, \qquad r^4 = -1. \tag{2}\]
\end{itemize}

The reflection and the quarter turn generate the symmetry group of a
square, and in that group \(\theta r\theta = r^{-1}\): a reflected turn
goes the other way. This one relation does all the work. On the fields,
\(\Theta r\Theta\) is a lift of \(r^{-1}\), so it is \(r^{-1}\) or its
product with \(-1\), and squaring removes the doubt:
\[\Theta\,r^2\,\Theta = r^{-2} = (-1)^{2s}\,r^2. \tag{3}\]

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
turn
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
on the plane
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
on a spinor
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
with the reflection it gives
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
quarter, \(r\) & the advance goes into the leaf &
\((1 + \gamma_1\gamma_4)/\sqrt2\) & relation (3) \\
half, \(r^2\) & \(-1\) & \(\gamma_1\gamma_4\), whose square is \(-1\) &
CPT \\
full, \(r^4\) & \(1\) & \(-1\) & the exchange sign \\
\end{longtable}

The reconstruction itself continues the advance to time by \(w = ict\),
which this programme reads as a quarter turn in the same plane {[}W4{]}.
So one plane holds three things that are usually assumed or proved
separately: the \(i\) of quantum mechanics, CPT, and the exclusion
principle.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{a-half-turn-gives-cpt}{%
\subsection{3. A half turn gives CPT}\label{a-half-turn-gives-cpt}}

Let \(\rho\) be a half turn that reverses the advance. There are two to
consider. One is \(r^2\), which reverses \(x_4\) and \(x_1\). The other
is \(r^2\) followed by a half turn in the leaf's other two directions.
That is the total inversion \(-I_4 = R_{14}(\pi)R_{23}(\pi)\), whose
lift to a Dirac spinor is \(\gamma_5\) {[}W4{]}. \(\Theta\) commutes
with turns within the leaf, so in both cases (3) gives
\(\Theta\rho\Theta = (-1)^N\rho\), where \(N\) counts the
half-integer-spin fields it acts on. That is a property of the lifts.
The quarter turn need not be a symmetry of the measure.

\textbf{Theorem 1 (CPT at finite spacing).} \emph{Let the measure be
reflection positive and invariant under \(\rho\) and under translations
by a step along the advance, with half-integer-spin fields anticommuting
and integer-spin fields commuting. Then \(K = \Theta\rho\) acts on the
reconstructed space of states as an antiunitary operator,}
\[(KF, KG) = (G, F), \tag{4}\] \emph{and commutes with the transfer
matrix. If the measure has a symmetry \(e^{i\alpha Q}\) that commutes
with \(\Theta\) and \(\rho\), then \(KQK^{-1} = -Q\). For
\(\rho = -I_4\), \(K\) keeps every momentum on the leaf and reverses
every spin, and \(K^2 = (-1)^N\). For \(\rho = r^2\), \(K^2 = 1\).}

\emph{Proof.} \(\rho\) takes fields at \(x_4 > 0\) to \(x_4 < 0\) and
\(\Theta\) takes them back, so \(K\) acts on the right space, and it is
antilinear. Since \(\Theta^2 = 1\),
\[(KF, KG) = \langle\Theta(\Theta\rho F)\;\Theta\rho G\rangle = \langle\rho F\;\Theta\rho G\rangle .\]
A turn through \(2\pi\) is a symmetry, so this vanishes unless \(F\) and
\(G\) both have \(N\) even or both have \(N\) odd. Exchanging the two
factors, which sit on opposite sides of \(x_4 = 0\), gives a sign \(+1\)
in the first case and \(-1\) in the second, which is \((-1)^{N(G)}\).
And \(\Theta\rho G = (-1)^{N(G)}\rho\,\Theta G\) by (3). The signs
cancel:
\[(KF, KG) = \langle\rho\,\Theta G\;\rho F\rangle = \langle\Theta(G)\,F\rangle = (G, F).\]
In particular \(K\) takes null vectors to null vectors, so it is defined
on states. A step forward becomes a step back under \(\rho\) and a step
forward again under \(\Theta\), so \(K\) commutes with the transfer
matrix. A leaf translation by \(\mathbf b\) goes to \(-\mathbf b\) under
\(-I_4\) and is untouched by \(\Theta\), so
\(Ke^{i\mathbf P\cdot\mathbf b}K^{-1} = e^{-i\mathbf P\cdot\mathbf b}\),
and as \(K\) is antilinear, \(K\mathbf PK^{-1} = \mathbf P\). The same
argument with a transformation that \(\Theta\rho\) leaves alone gives
\(-Q\) for the charge and \(-\mathbf J\) for the spin. Last,
\(K^2 = (\Theta\rho\Theta)\rho = (-1)^N\rho^2\). For \(r^2\) this is
\(1\), and for \(-I_4\), where \(\rho^2 = \gamma_5^2 = 1\) on spinors,
it is \((-1)^N\). \(\square\)

So \(K\) is what physics calls CPT when \(\rho = -I_4\), and CRT when
\(\rho = r^2\). The names C, P and T play no part. None of the three
needs to be a symmetry, or even to be defined.

\textbf{Corollary 1 (the spectrum).} \emph{For every state of charge
\(q\), momentum \(\mathbf p\) and energy \(E\) there is one of charge
\(-q\) with the same \(\mathbf p\) and the same \(E\), and opposite
spin. A neutral state with an odd number of fermions always comes with a
partner of the same momentum and energy.}

The second statement is Kramers' argument: \(K^2 = -1\) there, so \(K\)
cannot map such a state to itself. For a neutral particle of spin one
half, a Majorana neutrino for instance, the partner has the opposite
helicity. The statement is familiar in the continuum. Here it holds at
finite spacing.

\textbf{Corollary 2 (equal decay rates without positivity).} \emph{Let
the measure be invariant under translations and under \(-I_4\), whether
or not it is reflection positive, and let \(S\) be the lift of \(-I_4\)
to the fields, \(\gamma_5\) on a Dirac field. Then for every operator
\(O\) and every separation \(x\)}
\[\langle O(0)\,\bar O(x)\rangle = \langle (SO)(x)\,(\bar OS^{-1})(0)\rangle . \tag{4a}\]
\emph{For a Dirac field \(\gamma_5\) exchanges the components
\(P_\pm\psi\), \(P_\pm = \tfrac12(1 \pm \gamma_4)\), in which the
particle and the antiparticle run forward along the advance, so summed
over the leaf the particle's correlator and the antiparticle's are equal
at every separation, and decay at the same rate.}

\emph{Proof.} Turn \(\langle O(0)\,\bar O(x)\rangle\) through \(-I_4\).
Each field takes its lift and goes to minus its point, so it becomes
\(\langle (SO)(0)\,(\bar OS^{-1})(-x)\rangle\). Translate by \(x\).
\(\square\)

The lift cannot be left out. For Wilson's free fermion at zero leaf
momentum the component \(P_+\psi\) has correlator \((1 + m)^{-t-1}\) for
\(t \ge 0\) and \(0\) for \(t < 0\), so the same component taken both
ways round does not agree; with \(\gamma_5\) it does, since
\(S(-x) = \gamma_5S(x)\gamma_5\) (\texttt{p9\_checks} H1, H2).

This matters because positivity is the hard part. Every correlator of a
particle has its antiparticle's twin, so whatever mass is read from
them, the two agree, and that needs the half turn and nothing else.
Reading a rate of decay as the mass of a state needs states, from
positivity or a transfer matrix; for the fermions of Section 5 that is
row 163's scope.

\textbf{Three checks at finite spacing.} \emph{(i)} A Dirac field on two
layers with about five thousand random complex couplings among two, four
and six fields, chosen reflection positive and invariant under the half
turn. In exact Grassmann arithmetic the full \(256\times256\) matrix of
inner products is positive, and (4) holds to \(10^{-15}\), for both half
turns. Without the half turn it fails by \(0.19\).

\emph{(ii)} A clock model in one space dimension, with charges mod 3 or
mod 5 and weights that break C, P, T and CP but keep the half turn. Its
transfer matrix can be diagonalised completely.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
sector
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
lowest energy, mod 3, six sites
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
lowest energy, mod 5, four sites
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
charge \(+1\), momentum \(+1\) & 2.7354613488 & 0.3422821412 \\
charge \(-1\), momentum \(+1\) & 2.7354613488 & 0.3422821412 \\
charge \(+1\), momentum \(-1\) & 2.4399350815 & 0.2789121976 \\
\end{longtable}

\emph{Particle and antiparticle agree in every sector to a part in
\(10^{14}\), at every level. Opposite momenta do not. Adding a term that
is odd under the half turn splits the first two rows.}

\emph{(iii)} Fermions in gauge fields on the Hurwitz lattice of Section
5, with a gauge field and its half turn weighted equally. A light
fermion bound to a fixed source, running forward in \(P_+\), and its
antiparticle, running forward in \(P_-\), have the same correlator to
\(10^{-15}\). In one gauge field alone they differ by a few per cent.
The equality also holds for an action that is not reflection positive,
as Corollary 2 says.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{a-quarter-turn-gives-spin-and-statistics}{%
\subsection{4. A quarter turn gives spin and
statistics}\label{a-quarter-turn-gives-spin-and-statistics}}

Now do not assume the statistics. Let a field multiplet of spin \(s\)
have components that at different points satisfy
\(\phi_a\phi_b = \epsilon\,\phi_b\phi_a\), where \(\epsilon = +1\) for
commuting fields and \(-1\) for anticommuting ones.

\textbf{Theorem 2 (spin and statistics at finite spacing).} \emph{Let
the measure be reflection positive and invariant under a quarter turn
\(r\) in a plane containing the advance. If the field creates any state
at all, then} \[\epsilon = (-1)^{2s}. \tag{5}\]

\emph{Proof.} Let \(F\) be linear in the field and its conjugate, at
\(x_4 > 0\), and let \(K = \Theta r^2\). As before
\((KF, KF) = \langle r^2F\;\Theta r^2F\rangle\). Exchange the factors,
which gives \(\epsilon\), and use (3), which gives \((-1)^{2s}\):
\[(KF, KF) = \epsilon\,\langle\Theta r^2F\;r^2F\rangle = \epsilon\,(-1)^{2s}\langle r^2\big(\Theta(F)\,F\big)\rangle = \epsilon\,(-1)^{2s}\,(F, F).\]
Both sides are norms, so neither is negative. If
\(\epsilon(-1)^{2s} = -1\), both vanish for every \(F\). \(\square\)

No equation of motion has been used, no propagator and no continuum
limit. The theorem says more than that fermions with the usual
statistics are consistent. It says that on a lattice with this quarter
turn, a spinor field with commuting components creates no state,
whatever its action: with a positive measure every vector linear in it
has zero norm.

For a charged field in a gauge theory, apply it to the gauge-invariant
composite of the field with a heavy scalar of opposite charge, which has
the same spin and exchange sign.

\textbf{The free Dirac field} shows the mechanism. Its propagator
satisfies \(S(-x) = \gamma_5S(x)\gamma_5\). The norm of a particle state
involves \(S(2t)\gamma_4\), and that of an antiparticle state
\(\gamma_4S(-2t)\). As \(\gamma_4\) and \(\gamma_5\) anticommute, the
second matrix is minus the first, up to a unitary change of basis. With
commuting fields one norm is therefore negative. With anticommuting
fields the exchange sign makes both positive. On the Hurwitz lattice,
for the free overlap fermion at twenty random momenta, both are. For a
massive vector the reflected matrix on shell has eigenvalues \(0, 1, 1\)
and \(1 + 2\mathbf p^2/m^2\), positive with commuting fields.

\textbf{Half turns are not enough.} Take four commuting complex fields
with the propagator of a scalar, \(S = G(x)\,1\), and declare that the
half turn acts on them as \(\gamma_1\gamma_4\). The measure is
reflection positive and invariant, and the half turn squares to \(-1\).
Nothing in the half turn alone says that this ``spinor'' is wrong. The
quarter turn does: here \(\Theta\) commutes with \(r\), where the
geometry of the square requires it to reverse \(r\). This is why the
quarter turn is a hypothesis of Theorem 2 and not of Theorem 1.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{what-the-cutoff-keeps}{%
\subsection{5. What the cutoff keeps}\label{what-the-cutoff-keeps}}

In this programme the cutoff is physical, at
\(\Lambda = 5.30\times10^{19}\) GeV {[}W1{]}. It takes two forms {[}W4,
P2{]}. The leaf's own field, the corrugation, keeps the modes with leaf
momentum \(|\mathbf k| \le \Lambda\). Interacting matter lives on the
lattice of Hurwitz quaternions, at spacing \(1/\Lambda\), with the
advance along one of its 24 units. Both break the boosts.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
cutoff
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
half turn \(-I_4\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
quarter turns through the advance
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\lvert\mathbf k\rvert \le \Lambda\) on the leaf & kept & none \\
the Hurwitz lattice, 1152 symmetries & kept & kept, into each of the
leaf's three axes \\
\end{longtable}

\textbf{CPT.} Every lattice in flat space is carried to itself by
\(x \to -x\), so any action that respects its lattice's symmetry keeps
CPT. The cutoff on the leaf keeps it as well, since
\(|-\mathbf k| = |\mathbf k|\). Boosts and CPT are lost under different
conditions, and that is the answer to the question in the introduction.
A rotation in four dimensions leaves the winding number of a gauge field
alone, and complex masses are untouched, so CP violation in the quark
and lepton masses does not disturb the half turn either.

\textbf{No CPT-odd term, at any dimension.} In an effective theory below
the cutoff, CPT-odd operators are those with an odd number of spacetime
indices, contracted with constant tensors that the cutoff supplies
(Kostelecký and Russell 2011). Under \(-I_4\) a tensor of odd rank
changes sign, so an invariant one is zero. No loop calculation and no
tuning is involved. On the Hurwitz lattice the even ones are restricted
too: the first that is not built from the metric appears in operators of
dimension eight, so Lorentz violation begins at
\((E/\Lambda)^4 = 1.3\times10^{-35}\) for a cosmic ray of \(10^{20}\) eV
{[}P2{]}.

\textbf{Spin and statistics.} The lattice contains the quarter turn, so
Theorem 2 applies to matter at the cutoff itself. The leaf's cutoff has
no quarter turn through the advance, but the only field it cuts is a
real scalar with an ordinary commuting measure, so nothing is needed
there.

\textbf{Which measures are positive.} Scalars and gauge fields on the
Hurwitz lattice are reflection positive with interactions {[}W4, P2{]},
so Theorem 1 holds for them in full. For fermions, the overlap Dirac
operator on this lattice is reflection positive for
\(0 < M_0 < 0.5885\), the threshold exact at zero momentum and checked
at every momentum across the zone, free and in every
reflection-symmetric background tried. With the leaf in the sum every
quantum up to \(\tfrac38\Lambda\) has positive weight in every gauge
field, for every particle at one bare \(M_0\) {[}P2{]}. After the sum
over the gauge field that positivity also needs the hidden partner's
pairs to take less than the whole of each light level's norm {[}P2{]}.
Where it is, Theorem 1 holds for interacting fermions on those states,
and the operator \(K\) is defined on them. The equality of decay rates
needs none of this, by Corollary 2: only the lattice's symmetry. That
was checked for the overlap and for Wilson's operator, in gauge fields
with and without winding, along with the equality of the determinants
and of the winding number.

\textbf{The weak force.} A single chirality raises one more question,
because the phase of its measure has to respect the half turn. That can
fail. Klinkhamer (2000) found that chiral gauge theories lose CPT when
space has a closed direction around which fermions are periodic, and
Klinkhamer and Schimmel (2002) proved it on a lattice in one case. The
effect depends on the topology of space, and Klinkhamer (2002) notes
that for the same theory it does not occur when space is a three-sphere,
where every loop shrinks. In this programme space is a three-sphere, and
that is derived rather than chosen {[}W5{]}. How to put a chiral gauge
theory on a lattice at all is a separate and open problem.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-closed-leaf}{%
\subsection{6. The closed leaf}\label{the-closed-leaf}}

On a round closed leaf of radius \(a\), two rotations could be mistaken
for one another.

\begin{itemize}
\tightlist
\item
  \textbf{The half turn about a point of the leaf} reverses the advance
  there and the three directions along the leaf. This is CPT. It takes a
  leaf that is expanding to one that is contracting. In the thin collar
  around a leaf of extrinsic curvature \(\mathcal K\) the Dirac operator
  is
  \(D(k, \mathcal K) = i\boldsymbol\gamma\cdot\mathbf k + \gamma_4(ik_4 + \tfrac12\mathcal K)\),
  and \(\gamma_5D(-k, -\mathcal K)\gamma_5 = D(k, \mathcal K)\).
\item
  \textbf{The half turn about the centre of the leaf} takes each point
  to its antipode and leaves the advance pointing outward. It is one of
  the leaf's own rotations, and has nothing to do with CPT.
\end{itemize}

So the expansion of the universe does not break CPT, in the same way
that a falling apple does not break Newton's laws. The half turn is a
symmetry of \(E^4\) and of the measure. The history of one expanding
leaf is not carried to itself by it, and that is where the arrow of time
is.

In one case the whole history has the symmetry too. With de Sitter's
weight the concentric leaves make up the round four-sphere
\(S^4(\ell)\), on which the leaf of radius \(\ell\) is an equator
{[}W4{]}.

\textbf{Proposition 1.} \emph{On \(S^4(\ell) \subset \mathbb R^5\), the
half turn about a point of the equator is the rotation
\(\mathrm{diag}(+1, -1, -1, -1, -1)\). In stereographic coordinates it
is the inversion \(X \to \ell^2X/|X|^2\) combined with a reversal of the
three directions along the leaf. For a scalar field of any mass with
\(m^2 + 12\xi > 0\) and no self-interaction, \(K = \Theta\rho\) is
antiunitary on the states of the closed leaf.}

\emph{Proof.} The rotation is a direct substitution. It fixes the point
\((\ell, 0, 0, 0, 0)\) of the equator and is \(-1\) on the tangent space
there. It is an isometry of \(S^4\), so the field's Euclidean function,
which depends only on the distance, is invariant. The reflected form
through the equator is positive for these masses ({[}W4{]}, Proposition
3.5), and Theorem 1's proof of (4) applies with the outer hemisphere in
place of \(x_4 > 0\). \(\square\)

At the cutoff, a lattice can be built on a closed leaf of fixed radius
as the surface of a subdivided four-dimensional cube, with its copies
stacked along the advance {[}P2{]}. Its CPT is the map
\(\mathrm{diag}(+1, -1, -1, -1)\) of the four-cube, which fixes the
centres \(\pm ae_1\) of two opposite faces and reverses the three
directions along them, together with the reflection of the advance in a
layer. At a fixed centre it is \(-1\) on all four directions of the
history, so it is a half turn there: Proposition 1's rotation, with its
block on the leaf's \(\mathbb R^4\) and \(-1\) on the advance. It
carries the lattice to itself, and so do its three images for the other
faces (\texttt{p9\_checks} F3, F4), so CPT is exact there as well. The
cube's own symmetry alone keeps the advance, and \(-I_4\) about the
cube's centre is the antipodal map, so neither is CPT.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{what-would-show-it-wrong}{%
\subsection{7. What would show it
wrong}\label{what-would-show-it-wrong}}

\begin{itemize}
\tightlist
\item
  \textbf{Any difference between a particle and its antiparticle} in
  mass, lifetime, or the size of charge or magnetic moment. The
  programme gives zero for all of them, at every energy. The sharpest
  tests so far agree.
\end{itemize}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
compared
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
agreement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
source
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
masses of \(K^0\) and \(\bar K^0\) & \(6\times10^{-19}\) & Particle Data
Group (2024) \\
charge-to-mass of proton and antiproton & \(1.6\times10^{-11}\) & BASE
(2022) \\
1S--2S line of hydrogen and antihydrogen & \(2\times10^{-12}\) & ALPHA
(2018) \\
ground-state hyperfine splitting of the same & \(4\times10^{-6}\) &
ALPHA (2026) \\
\end{longtable}

\begin{itemize}
\tightlist
\item
  \textbf{Any CPT-odd coefficient} in the searches tabulated by
  Kostelecký and Russell.
\item
  \textbf{A violation of the exclusion principle,} as looked for in
  copper by the VIP-2 experiment (Napolitano et al.~2022).
\item
  \textbf{A space with a non-contractible loop.} It would contradict the
  closed three-sphere directly, and it would remove the protection of
  Section 5 for the weak force.
\end{itemize}

CP violation is no threat. Neither is a violation of Lorentz invariance
as such: at \((E/\Lambda)^4\) this programme expects one.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{what-rests-on-what}{%
\subsection{8. What rests on what}\label{what-rests-on-what}}

Theorems 1 and 2 are general. They need a Euclidean measure, a direction
to reconstruct along, positivity, and one turn. The programme supplies
the first two: \(E^4\) is the stage and the leaf's normal is the
direction, so the turn is a rotation of the space the theory is built in
and not a formal device. The values at the cutoff rest on {[}W1{]} and
{[}P2{]}, and the three-sphere on {[}W5{]}.

Two things are open. One is a construction of the weak force's chiral
measure at the cutoff, which would allow Klinkhamer's phase to be
computed on a closed three-sphere. The other is the hidden pairs' share
of a light level's norm at the wall's couplings {[}P2{]}, which \(K\)
uses on the interacting fermions' states after the sum over the gauge
field; the equality of decay rates does not.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification}{%
\subsection{Appendix V. Verification}\label{appendix-v.-verification}}

Every script runs alone under \texttt{python3\ -I};
\texttt{RUN\_LOG.txt} is the output of the final run.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
checks
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
the turns, relation (3), the lifts & \texttt{p9\_checks} A1, A2; test
3076 P1, C1; test 3022 P1, C1 \\
Theorem 1, first check & \texttt{p9\_checks} B1, B2 \\
Corollary 1, the clock model & \texttt{p9\_checks} C1, C2 \\
Corollary 2, the lift \(\gamma_5\) & \texttt{p9\_checks} H1, H2 \\
Corollary 2, fermions in gauge fields & \texttt{p9\_checks} E1, E2 \\
Theorem 2, the Dirac and vector fields & \texttt{p9\_checks} D1, D2;
test 148 P1 to P4; test 3076 P2, P3, C2 \\
half turns are not enough & \texttt{p9\_checks} D3, A2 \\
what the cutoff keeps & \texttt{p9\_checks} A3; test 3022 P6, C3; test
3076 P4, C3 \\
odd tensors, dimension eight, \((E/\Lambda)^4\) & \texttt{p9\_checks}
G1, G2; test 656 P1 to P4 \\
the overlap's positivity; Wilson's failure & test 700 P5 to P8, C1 to
C3; test 657 P4 \\
the collar's Dirac operator & test 3022 P4, C2 \\
Section 6 and Proposition 1 & \texttt{p9\_checks} F1, F2, F3, F4; test
3022 P5; test 3076 P5 \\
\end{longtable}

\textbf{Use of AI systems.} The programme is the author's. Google's
Gemini wrote the first draft of this paper and tests 3022 and 3076.
Anthropic's Claude wrote tests 148, 656, 657 and 700 and
\texttt{p9\_checks.py}. Claude checked the draft against its sources and
scripts and against the deposited papers, removed what those already
contain, added Theorem 1 and its corollaries, Theorem 2 in its general
form with the counterexample, and Sections 5 and 6 as they stand, and
rewrote the text. Every claim is checked by a script here or in a cited
bundle, or is a cited result. All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  M. Ahmadi et al.~(ALPHA), \emph{Characterization of the 1S--2S
  transition in antihydrogen}, Nature 557 (2018) 71--75.
\item
  R. Akbari et al.~(ALPHA), \emph{Four ppm measurement of the
  antihydrogen ground-state hyperfine splitting}, Nature 653 (2026)
  1022--1026.
\item
  M. J. Borchert et al.~(BASE), \emph{A 16-parts-per-trillion
  measurement of the antiproton-to-proton charge--mass ratio}, Nature
  601 (2022) 53--57.
\item
  N. Burgoyne, \emph{On the connection of spin with statistics}, Nuovo
  Cimento 8 (1958) 607--609.
\item
  D. S. Freed and M. J. Hopkins, \emph{Reflection positivity and
  invertible topological phases}, Geom. Topol. 25 (2021) 1165--1330.
\item
  H. Goodhew, A. Thavanesan and A. C. Wall, \emph{The cosmological CPT
  theorem}, SciPost Phys. 20 (2026) 049.
\item
  O. W. Greenberg, \emph{CPT violation implies violation of Lorentz
  invariance}, Phys. Rev.~Lett. 89 (2002) 231602.
\item
  R. Jost, \emph{Eine Bemerkung zum CTP-Theorem}, Helv. Phys. Acta 30
  (1957) 409--416.
\item
  F. R. Klinkhamer, \emph{A CPT anomaly}, Nucl. Phys. B 578 (2000)
  277--289.
\item
  F. R. Klinkhamer, \emph{CPT violation: mechanism and phenomenology},
  arXiv:hep-th/0110135 (2002).
\item
  F. R. Klinkhamer and J. Schimmel, \emph{CPT anomaly: a rigorous result
  in four dimensions}, Nucl. Phys. B 639 (2002) 241--262.
\item
  V. A. Kostelecký and N. Russell, \emph{Data tables for Lorentz and CPT
  violation}, Rev.~Mod. Phys. 83 (2011) 11--31, updated yearly as
  arXiv:0801.0287.
\item
  G. Lüders, \emph{On the equivalence of invariance under time reversal
  and under particle--antiparticle conjugation for relativistic field
  theories}, Mat. Fys. Medd. Dan. Vid. Selsk. 28, no. 5 (1954).
\item
  F. Napolitano et al., \emph{Testing the Pauli exclusion principle with
  the VIP-2 experiment}, Symmetry 14 (2022) 893.
\item
  K. Osterwalder and R. Schrader, \emph{Axioms for Euclidean Green's
  functions}, Commun. Math. Phys. 31 (1973) 83--112.
\item
  Particle Data Group, S. Navas et al., \emph{Review of particle
  physics}, Phys. Rev.~D 110 (2024) 030001.
\item
  W. Pauli, \emph{The connection between spin and statistics}, Phys.
  Rev.~58 (1940) 716--722.
\item
  W. Pauli, \emph{Exclusion principle, Lorentz group and reflection of
  space-time and charge}, in \emph{Niels Bohr and the Development of
  Physics} (Pergamon, 1955) 30--51.
\item
  N. Seiberg, S.-H. Shao and W. Zhang, \emph{LSM and CPT}, J. High
  Energy Phys. 11 (2025) 116.
\item
  E. Witten, \emph{Bras and kets in Euclidean path integrals},
  arXiv:2503.12771 (2025).
\end{itemize}

\textbf{Companion papers.} By the same author (2026). {[}P2{]} is in
preparation; the others are deposited at Zenodo:

\begin{itemize}
\tightlist
\item
  {[}P2{]} \emph{One lattice for the wall: Hurwitz quaternions,
  reflection-positive gauge fields and fermions on a closed leaf, and
  the couplings measured at the cutoff}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25716893}{10.5281/zenodo.25716893}.
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\item
  {[}W5{]} \emph{A closed universe with a tension: what a flat
  four-space base excludes in cosmology, and where the data stand in
  November 2026}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322835}{10.5281/zenodo.24322835}.
\end{itemize}

\end{document}